\documentclass[11pt,a4paper,twoside]{article}
\usepackage[hmargin=26mm,top=24mm,bottom=21mm,headheight=15pt,headsep=15pt,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage{microtype,fancyhdr,titlesec}
\usepackage[font=small,labelfont=sc,skip=6pt,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Xiaoyu Li},pdftitle={The Geometry of Step Sizes at the Silver Rate},
 pdfsubject={Rényi Entropy, Hausdorff Limits, and Arithmetic Tensor Costs},bookmarksnumbered=true}
\titleformat{\section}[block]{\centering\normalfont\large\bfseries}{\thesection.}{.5em}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 3pt}{9pt plus 1pt minus 2pt}
\titleformat{\subsection}[runin]{\normalfont\bfseries}{\thesubsection.}{.45em}{}[.]
\titlespacing*{\subsection}{0pt}{11pt plus 3pt minus 2pt}{.62em}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{9pt plus 2pt minus 4pt}%
 \setlength{\belowdisplayskip}{9pt plus 2pt minus 4pt}%
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathcal E}
\newcommand{\T}{\mathcal T}
\newcommand{\D}{\mathsf D}
\newcommand{\C}{\mathsf C}
\newcommand{\sq}[1]{\lVert #1\rVert^2}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\newcommand{\cost}{\mathsf{wt}}
\newcommand{\lp}{\log_2}
\newcommand{\F}{\mathcal F}
\newcommand{\Dkl}{D_{\mathrm{KL}}}

\newcommand{\para}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begingroup
\centering
{\fontsize{17.5}{22}\selectfont\mdseries The Geometry of Step Sizes at the Silver Rate\par}
\vspace{5pt}
{\large Rényi Entropy, Hausdorff Limits, and Arithmetic Tensor Costs\par}
\vspace{8pt}
{\large Xiaoyu Li\par}
\vspace{2pt}
{\small University of New South Wales\par}
{\small\href{mailto:xiaoyu.li2@unsw.edu.au}{\texttt{xiaoyu.li2@unsw.edu.au}}\par}
\endgroup
\smallskip
\renewenvironment{abstract}{\begin{list}{}{\leftmargin=1.8em\rightmargin=1.8em}\item\relax
\small\noindent\textsc{Abstract.}\enspace}{\end{list}}
\begin{abstract}
We study predetermined nonnegative step sizes for gradient descent on
smooth convex functions. Suppose the worst-case error after $n$ steps is
$O(n^{-p})$, where $p=\log_2(1+\sqrt2)$ is the Silver exponent.
Normalize the steps to sum to one and form the set of partial sums.
Every Hausdorff limit has positive finite Hausdorff measure in dimension
$1/p$. At almost every point for this measure, successive rescalings
along the largest complementary gaps converge to the same Cantor set.
The $j$th largest normalized step has order $j^{-p}$ over a positive
fraction of the ranks. We derive a sharp error bound in terms of
R\'enyi entropy, deduce the anytime lower bound and identify $1/p$
as the critical parameter for the gap between exact and robust
arithmetic costs of the step distribution.
\end{abstract}

\section{Introduction}

The Silver schedule for gradient descent is built by placing a long
step between two copies of a shorter schedule. Repeating this
construction gives the optimal decay rate of the worst-case error.
We ask how much of the geometry of this recursion survives in
\emph{every} schedule attaining that rate.

Let $f\colon\R^d\to\R$ be convex with $L$-Lipschitz gradient, $L>0$,
and let $x_\star$ minimize $f$. For $h=(h_1,\ldots,h_n)\in[0,\infty)^n$
put
\begin{equation}\label{setup}
 x_i=x_{i-1}-\frac{h_i}{L}\nabla f(x_{i-1}),\qquad
 \E_n(h)=\sup\frac{2(f(x_n)-f(x_\star))}{L\|x_0-x_\star\|^2}.
\end{equation}
The supremum is over all finite dimensions, all such $f,x_\star$,
and all $x_0\ne x_\star$. The schedule is fixed before the first
evaluation and may depend on $n$. We write $f_\star=f(x_\star)$ and
reduce to $L=1$ by replacing $f$ by $f/L$.

Unit steps give $\E_n\le 1/n$. Altschuler and Parrilo~\cite{AP}
obtained the \emph{Silver rate} $O(n^{-p})$, where
\[
 \rho=1+\sqrt2,\qquad p=\lp\rho=1.27155\ldots,\qquad \nu=1/p.
\]
Ye and Liu~\cite{YL} proved optimality of the exponent and Jeong
and Hong~\cite{JH} proved the matching lower bound up to constants.
A family is \emph{rate-optimal} if $\E_n(h)\le A n^{-p}$ with one
constant $A$ along its sequence of budgets $n\to\infty$.

For $S=\sum_i h_i>0$ lay the steps end to end on the unit interval.
Write
\begin{equation}\label{law}
 q_i=h_i/S,\qquad E(h)=\{0,q_1,q_1+q_2,\ldots,1\}.
\end{equation}
Let $C_\rho$ be the Cantor set obtained from $[0,1]$ by retaining
at each stage the left and right subintervals of relative length
$1/\rho$.

\begin{theorem}[Geometry at the Silver rate]\label{three}
In a rate-optimal family the $j$th largest weight satisfies
$q_{(j)}\asymp_A j^{-p}$ for $1\le j\le c_A n$ with $c_A>0$,
and the upper bound holds at every rank.
Every subsequential Hausdorff limit $E$ of $E(h)$ satisfies
\[
             \dim_H E=\nu,\qquad 0<\mathcal H^\nu(E)<\infty .
\]
Split $[0,1]$ recursively at the largest gap of $E$ in each interval,
taking the leftmost in a tie. For $\mathcal H^\nu$-almost every $x\in E$,
the pieces of $E$ in the successive intervals containing $x$, rescaled
to $[0,1]$, converge in Hausdorff distance to $C_\rho$.
\end{theorem}

For the Silver schedule itself $E(h)$ converges to $C_\rho$. Sort
the same steps in decreasing order and the limit becomes countable
(Figure~\ref{fig:clock}). The power sums $\sum_i q_i^\beta$ are unchanged,
as is the length of each fixed-radius neighborhood of the endpoints.

\para{Step sizes and error}
Ma and Chen~\cite[Sections~5--6]{MC} ranked the excesses
$(h_i-1)_+$ to bound the error from below. Theorem~\ref{main} goes
from an error bound to bounds at each rank. If a point is sampled
uniformly from $[0,1]$, the index of the step containing it has law
$q$. For any schedule with $S>0$ and each fixed $\beta>\nu$,
\[
              \E_n(h)\gtrsim_\beta n^{-p}2^{(p-1)H_\beta(q)} ,
\]
where $H_\beta$ denotes R\'enyi entropy in bits. Repeated Silver
blocks attain this bound up to constants at every scale of effective
support. The Shannon case at record times gives the anytime
exponent $2p/(1+p)$.

\para{Geometry and arithmetic cost}
Section~\ref{geometrymain} uses covers by intervals of varying length
and then successive gaps to prove local convergence. In Section~\ref{audiences}
we encode $q$ by a tensor in the setting of arithmetic tensor
geometry~\cite{ATG}. The exact
cost is a convex function of the distance a label travels. The robust
cost is its tangent at unit distance. Their difference is
\[
           \Delta_h(\ell)=\lp\sum_i q_i^\ell-(1-\ell)H(q).
\]
Since $H(q)$ stays bounded at the Silver rate, the threshold for a
bounded difference follows from the power sums. In Section~\ref{problems}
a permutation preserves both costs while changing the error by a
factor of order $n^{2p}$.

\para{Relation to the companion paper}
The law in~\cite{hexagon:2612.03862v1} assigns weights to the two children
and the intervening step excess. Here $q$ assigns one weight per step.
Section~\ref{pre} and Appendix~\ref{geoproof} state the estimates we use
from~\cite{hexagon:2612.03862v1}.

\section{Preliminaries}\label{pre}

All entropies are in bits. We use $\ln$ for the natural logarithm.
For probability vectors put
\[
 H(q)=-\sum_iq_i\lp q_i,\qquad
 H_\beta(q)=\frac{\lp\sum_i q_i^\beta}{1-\beta},\qquad
 \Dkl(q\Vert u)=\sum_iq_i\lp(q_i/u_i).
\]
Here $\beta>0$ and $H_1=H$ by continuity. Zero masses contribute
zero, and a positive mass over a zero denominator gives infinite
relative entropy. Write $a\lesssim_A b$ for $a\le C_A b$ and
$a\asymp_A b$ for both inequalities. Unsubscripted constants are
absolute. We write $x_+=\max(x,0)$.

\subsection{Scales and balanced joins}\label{uppersec}
The scale of a contiguous block is one plus the sum of its steps.
Start with empty blocks at the leaves of an ordered full binary
tree $\T$. The \emph{balanced join} of the left and right blocks
of scales $X,Y$ inserts between them a step $1+b$ given by
\begin{equation}\label{join}
 W=X+Y+b,\qquad bW=XY,\qquad
 W=J(X,Y)=\frac{X+Y+\sqrt{(X+Y)^2+4XY}}{2}.
\end{equation}
Write $h(\T)$ for the list and $W_\T$ for its scale. See
also~\cite{AP,GSW}.

\begin{proposition}[Balanced composition, {\cite[Appendix~A]{hexagon:2612.03862v1}}]\label{upper}
A tree with $n+1$ leaves satisfies
\begin{equation}\label{treeerr}
 \E_n(h(\T))=(2W_\T-1)^{-1}.
\end{equation}
More precisely, set $v_z=\nabla f(z)$, $u_z=z-v_z$,
$F_z=f(z)-\|v_z\|^2/2$. If $h(\T)$ sends $s$ to $r$, then
for $W=W_\T$ and every $z$,
\[
 C_W(s,r;z)=\|s-u_z\|^2-\|u_r-u_z\|^2-W^2\|v_r\|^2
                 -2W(F_r-F_z)\ge0.
\]
\end{proposition}

Since $J(X,X)=\rho X$, the complete tree of depth $k$ gives the
Silver schedule~\cite{AP} of scale $\rho^k$,
\begin{equation}\label{silver}
 H_0=(),\qquad H_{k+1}=(H_k,1+\rho^{k-1},H_k),\qquad
 \E_{2^k-1}(H_k)=(2\rho^k-1)^{-1}.
\end{equation}
Its $i$th step can equivalently be read from the dyadic valuation
\begin{equation}\label{clock}
              h_i=1+\rho^{v_2(i)-1},
       \qquad v_2(i)=\max\{j\ge0:2^j\mid i\}.
\end{equation}
Here $k\ge0$ in the recursion and $1\le i<2^k$ in \eqref{clock}.
Indeed the middle position of $H_{k+1}$ is $2^k$, and translating
any index $1\le i<2^k$ by $2^k$ preserves its valuation.

\subsection{Covers of the partial sums}
Put $t_0=0$, $t_j=\sum_{i\le j}h_i$ and $\mathcal X(h)=\{t_0,\ldots,t_n\}$.
For a finite subset $F$ of the line define
\begin{equation}\label{contentdef}
 \mathcal V_\nu(F)=\inf\left\{\sum_{j=1}^m(1+|I_j|)^\nu:
          F\subseteq\bigcup_{j=1}^m I_j\right\},
 \qquad V_\nu(h)=\mathcal V_\nu(\mathcal X(h)),
\end{equation}
where the $I_j$ are closed intervals, possibly singletons.
For $D\subseteq\{1,\dots,n\}$ delete the entries indexed by $D$.
The $|D|+1$ remaining blocks, including empty ones, form a family
$\mathcal I(D)$. Put
\[
 W(I)=1+\sum_{i\in I}h_i,\qquad
 B(D)=\sum_{I\in\mathcal I(D)}W(I)^\nu.
\]
Then
\begin{equation}\label{anycuts}
                     V_\nu(h)=\min_D B(D).
\end{equation}
Indeed, the span of the partial sums belonging to each block is an
interval of length $W(I)-1$. Conversely, given a finite cover, merge
overlapping intervals, discard intervals containing no partial sums,
and trim the rest to the extreme points they contain. These operations
do not increase the cost, by subadditivity of $x^\nu$. Each passage
between successive intervals now determines one deleted step.
\subsection{Bounds from gradient descent}
Write $r=\E_n(h)$. The one-dimensional function with $f(0)=0$ and
$f'(x)=\min(x,1/(1+2S))$ keeps the iterates from $x_0=1$ on its
constant slope. Direct substitution gives
\begin{equation}\label{flat}
                      r\ge (1+2S)^{-1}.
\end{equation}
Two stronger bounds come from the prescribed cut estimate of~\cite[Section~5.1]{hexagon:2612.03862v1}.

\begin{proposition}[Covering and counting, {\cite{hexagon:2612.03862v1}}]\label{cover}
For all nonnegative lists,
\begin{equation}\label{mainrate}
 r\gtrsim V_\nu(h)^{-p}\ge(n+1)^{-p}.
\end{equation}
For an absolute $t_*>1$ and all $t_*\le t\le R=1/(2r)$,
\begin{equation}\label{finiteineq}
 t^\nu\left(1+\sum_{h_i\ge t}(1+\ln(h_i/t))\right)\lesssim n .
\end{equation}
\end{proposition}
For \eqref{finiteineq} use the cut at every index in the cited estimate. Using the trivial
bound below $t_*$ yields
\begin{equation}\label{count}
 t^\nu\#\{i:h_i\ge t\}\lesssim n\qquad(0<t\le R).
\end{equation}
The count \eqref{count} also follows from Jeong and
Hong~\cite[Theorem~2.2]{JH}. Indeed, for $R>1$ and $L=1$,
strong convexity with modulus $1/R$ bounds the squared distance ratio
by $Rr=1/2$, as required there. For $R\le1$ the count is trivial.

\section{The distribution of the steps}\label{rankapp}

\subsection{The decreasing rearrangement}
Write the steps in order of size, $h_{(1)}\ge\cdots\ge h_{(n)}$.
\begin{theorem}[Rearrangement]\label{main}
For every $A>0$ there exists $c_A\in(0,1)$ such that
$\E_n(h)\le An^{-p}$ implies
\begin{equation}\label{rank}
 h_{(j)}\lesssim_A(n/j)^p\quad(1\le j\le n),\qquad
 h_{(j)}\gtrsim_A(n/j)^p\quad(1\le j\le c_A n).
\end{equation}
\end{theorem}
The restriction on the second range is necessary, since appending a
number of zero steps comparable to the original length preserves the
order of the error.

\begin{proof}[Proof of Theorem~\ref{main}]
Fix $A$ and assume $r\le An^{-p}$. By \eqref{mainrate},
$R=1/(2r)\asymp_A n^p$. We may first suppose $n$ sufficiently large
that $R\ge t_*$. At $t=R$ the logarithmic term in \eqref{finiteineq}
for the full set of cuts gives
\[
                   \sum_{h_i\ge R}(1+\ln(h_i/R))\lesssim_A 1.
\]
Hence $h_{(1)}\lesssim_A n^p$ and there are only $O_A(1)$ terms above
$R$. For the other ranks the upper estimate follows from \eqref{count}.
In particular
\begin{equation}\label{totalmass}
                      S=\sum_{i=1}^n h_i\asymp_A n^p
\end{equation}
by \eqref{flat} and $p>1$.

For the reverse bound fix a rank $j$ and cut only the steps strictly
larger than $t=\max\{1,h_{(j)}\}$. Thus $D=\{i:h_i>t\}$ and $N=|D|<j$,
even in the presence of ties. The sum of the block scales is the residual
mass of Ma and Chen~\cite[eqs.~(22) and~(24)]{MC}. The upper rank bound
just proved gives $\#\{i:h_i\ge u\}\lesssim_A n u^{-\nu}$ for \emph{all}
$u>0$. Hence
\[
 D_N=\sum_{I\in\mathcal I(D)}W(I)=N+1+\sum_{h_i\le t}h_i
 \le 1+\int_0^t\#\{i:h_i\ge u\}\,du\lesssim_A nt^{1-\nu}.
\]
By \eqref{mainrate}, \eqref{anycuts} and concavity,
\[
 n\lesssim_A V_\nu(h)\le B(D)
 \le j^{1-\nu}D_N^\nu\lesssim_A j^{1-\nu}(nt^{1-\nu})^\nu .
\]
It follows that $t\gtrsim_A(n/j)^p$. For $j\le c_A n$ with $c_A$
sufficiently small this forces $t>1$, so $t=h_{(j)}$.

For bounded $n$, choose $c_A$ so that the latter range is empty.
On the quadratic $f(x)=u x^2/2$ the polynomial
$P(u)=\prod_i(1-uh_i)$ satisfies $|P(u)|\le\sqrt{2A}$ on $[1/2,1]$.
Interpolation at $n+1$ fixed points bounds $-P'(0)=S$ and gives the
remaining upper estimates.
\end{proof}
Dividing \eqref{rank} by \eqref{totalmass} gives the normalized
rank estimates. In particular, for each fixed $\beta>0$,
\begin{equation}\label{series}
 \sum_i q_i^\beta\asymp_{A,\beta}\sum_{j=1}^n j^{-p\beta}.
\end{equation}
The sum on the right grows as $\ln n$ at $\beta=\nu$.

\subsection{The entropy bound}\label{real}
The effective number of steps of order $\beta$ is $2^{H_\beta(q)}$.
For $m$ equally sized positive steps and any number of zeros it
equals $m$.
\begin{theorem}[Entropy and final error]\label{frontier}
Let $\nu=1/p$. For any prescribed nonnegative list with $S>0$ and each
fixed $\beta>\nu$,
\begin{equation}\label{front}
 \E_n(h)\ \gtrsim_\beta\ n^{-p}\,
 2^{(p-1)H_\beta(q)} .
\end{equation}
The order is attained at every scale of effective support, up to
constants. The conclusion fails at $\beta=\nu$.
\end{theorem}

For an effective support of order $n^\theta$ the best possible
exponent is $p-(p-1)\theta$. At the Silver rate the Shannon entropy
stays bounded as the budget grows.

\begin{proof}[Proof of the lower bound]
Write $r=\E_n(h)$. We first prove the envelope
\begin{equation}\label{envelope}
               q_{(j)}\le C n^p r\, j^{-p}.
\end{equation}
For $r\ge1/4$ this is immediate. Otherwise $S\ge1/(4r)$
by \eqref{flat}. Applying \eqref{count} at
$t=\min\{h_{(j)},1/(2r)\}$ for a positive step gives
$t\lesssim(n/j)^p$. If $t=h_{(j)}$ divide by $S$. In the other
case $r(n/j)^p\gtrsim1$ and $q_{(j)}\le1$ suffices.

Set $B=Cn^p r\ge1$ by \eqref{mainrate}, enlarging $C$ if needed,
and put $M=B^{1/(p-1)}$. For $\nu<\beta<1$, concavity on the
first $\lfloor M\rfloor$ terms and \eqref{envelope} on the rest give
\[
 \sum_j q_j^\beta\le M^{1-\beta}
       +B^\beta\sum_{j>M}j^{-p\beta}\lesssim_\beta M^{1-\beta}.
\]
Hence $H_\beta(q)\le\lp M+O_\beta(1)$, which is \eqref{front}.
The remaining orders follow since $H_\beta$ is nonincreasing in
$\beta$ by convexity of $\lp\sum_i q_i^\beta$.
\end{proof}

\para{The anytime bound}
An infinite schedule must work at every budget. At a record time
the last step can overshoot the minimizer. If the record is small
relative to the sum, the step index has high entropy. Combining
the record-time argument of Tsai et al.~\cite[Section~4.1]{TFZH}
with \eqref{front} gives a constant-factor counterpart
of~\cite[Theorem~1.2]{YL}, matching the rate of Zhang et al.~\cite{ZLDC}.

\begin{corollary}[Infinite schedules]\label{any}
For every infinite sequence $h_i\ge0$,
\[
 \limsup_{n\to\infty}n^{2p/(1+p)}\E_n(h_{1:n})\gtrsim1 .
\]
\end{corollary}
\begin{proof}
For bounded steps \eqref{flat} suffices. Otherwise take arbitrarily
late records $M=h_n=\max_{i\le n}h_i\ge2$. Write $S=\sum_{i\le n}h_i$
and $r=\E_n(h_{1:n})$. Starting from one with
$f'(x)=\min\{x,\delta\}$, $\delta=(1+S-M)^{-1}$, gives
$x_{n-1}=\delta$ and $x_n=(1-M)\delta$. Thus
\[
 r\ge\left(\frac{M-1}{1+S-M}\right)^2\ge\left(\frac M{2S}\right)^2 .
\]
Since $H(q)\ge-\lp\max_i q_i=\lp(S/M)$, \eqref{front} at $\beta=1$ gives
\[
 r\gtrsim n^{-p}(S/M)^{p-1}\gtrsim n^{-p}r^{-(p-1)/2}.
\]
Rearranging proves the claim.
\end{proof}

\subsection{Sharpness at prescribed entropy}\label{blocks}

Let $b=2^k$. Append a unit step to $H_k$ to form a block of length $b$.
Repeat the block $m=\lfloor n/b\rfloor$ times and finish with $n-mb$
unit steps. Denote this list by $G_{n,b}$.

\begin{proposition}[Repeated Silver blocks]\label{block}
Uniformly in $n$ and dyadic $b\le n$, for $g=G_{n,b}$,
\begin{equation}\label{profile}
 \E_n(g)\asymp n^{-p}m^{p-1},\qquad
 q_{(j)}(g)\asymp m^{-1}\max(1,j/m)^{-p}.
\end{equation}
In particular for each $\beta>\nu$, $H_\beta(q(g))=\lp m+O_\beta(1)$.
\end{proposition}
\begin{proof}
Each full block has mass $W=\rho^k=b^p$. In the notation of
Proposition~\ref{upper}, it takes $s$ to $r$ and then to $u_r$.
The two choices $z=s,x_\star$ in $C_W(s,r;z)\ge0$ give respectively
\begin{align*}
 2W(f(r)-f(s))&\le -(W-1)(\sq{v_s}+W\sq{v_r})-\sq{u_r-u_s},\\
 2W(f(r)-f_\star)&\le\sq{s-x_\star}-\sq{u_r-x_\star}.
\end{align*}
The final unit step decreases the objective and places the next block
exactly at $u_r$. Thus the second inequality telescopes and
$\E_n(g)\le1/(mW)$. Total mass is between $mW$ and $2mW$.
Equation~\eqref{flat} gives the other direction.

In one full block, for $j=0,\ldots,k-1$ there are $b/2^{j+1}$
steps of size $1+\rho^{j-1}$, plus the unit step. Hence its $i$th
largest step is comparable to $(b/i)^p$. Repetition duplicates each
rank $m$ times. The trailing ones preserve the comparison since
$mb\le n<2mb$. This proves \eqref{profile}. The entropy upper bound
follows from the profile as in Theorem~\ref{frontier}. The largest
probability is $O(1/m)$, giving the reverse bound.
\end{proof}

With $m=1,n=b$ the series at the critical order is harmonic,
so $H_\nu(q)=\lp\ln n/(1-\nu)+O(1)$ as $n\to\infty$.
This proves failure at the endpoint and finishes
Theorem~\ref{frontier}. Varying $b$ covers every effective support
between $1$ and $n$ within a constant factor.

\begin{corollary}[Majorization by repeated blocks]\label{major}
For every nonnegative list $h$ with $S>0$ there is a $g=G_{n,b}$ with
$\E_n(g)\lesssim\E_n(h)$ such that $q(h)$ majorizes $q(g)$.
That is, every sum of the largest $j$ probabilities is at least as
large for $h$ as for $g$.
\end{corollary}
\begin{proof}
Put $A=C n^p\E_n(h)\ge1$ as in \eqref{envelope}, and set
$L=K A^{1/(p-1)}$ for a sufficiently large absolute $K$.
If $L>n$ take all unit steps. Otherwise take the largest power of two
$b\le n/L$, so $L/2\le m\le2L$. By \eqref{profile} the error has the
claimed bound and $q_{(j)}(g)\ge A j^{-p}\ge q_{(j)}(h)$ for $j>m$.
Compare tail sums for ranks at least $m$. Before $m$ use concavity
of the partial sums for $h$ and the equal top $m$ entries for $g$.
\end{proof}

\para{All orders, including the critical one}
The same comparison describes what happens as the entropy order drops
through $\nu$. Put $M=\min\{n,\max\{1,(n^p\E_n(h))^{1/(p-1)}\}\}$. Then
\begin{equation}\label{allorders}
 2^{H_\beta(q(h))}\ \lesssim_\beta\
 \begin{cases}
 M, &\beta>\nu,\\
 M(1+\ln(n/M))^{1/(1-\nu)}, &\beta=\nu,\\
 M(n/M)^{(1-p\beta)/(1-\beta)}, &0<\beta<\nu .
 \end{cases}
\end{equation}
The repeated blocks realize all three orders of magnitude simultaneously.
Indeed, in Corollary~\ref{major} we have $m\asymp M$. Majorization
increases $\sum q_i^\beta$ for $\beta>1$ and decreases it for
$0<\beta<1$ by convexity and concavity, respectively. To see this,
$\sum_i(q_i-t)_+=\max_k(\sum_{i=1}^k q_{(i)}-kt)$ increases under
majorization. Convex piecewise linear functions are affine functions
plus nonnegative sums of these hinges. Approximation by chords gives
the comparison for all continuous convex functions. Hence
$H_\beta(q(h))\le H_\beta(q(g))$, also at $1$ by continuity.
For $0<\beta<1$ equation~\eqref{profile} gives
\[
 \sum_j q_{(j)}(g)^\beta\asymp_\beta
 m^{1-\beta}\left(1+\int_1^{n/m} x^{-p\beta}\,dx\right).
\]
This gives the last two lines and explains why $1/p$ occurs. The
tail first becomes summable when $p\beta>1$.
\section{The geometry of partial sums}\label{geometrymain}
In any ordering a cover by intervals of length $t$ needs at least
$1+\#\{i:q_i>t\}$ intervals, since none can cross a gap longer than $t$.
Order enters when the intervals in the cover may have different lengths.

\subsection{Hausdorff limits of the partial sums}\label{clockset}
For compact sets $E,F$ let $d_H(E,F)$ be the least $t\ge0$ such
that each lies in the closed $t$-neighborhood of the other.
We write $E_t$ for this neighborhood of $E$.
The Hausdorff measure $\mathcal H^\nu(E)$ is the limit, as
$\eta\downarrow0$, of the infimum of $\sum_j |I_j|^\nu$ over countable
interval covers of $E$ with $|I_j|\le\eta$.

\begin{theorem}[Dimension of limiting sets]\label{dim}
Suppose $r=\E_n(h)\le An^{-p}$. For all sufficiently large $n$
and any finite cover of $E(h)$ by intervals $I_j$,
\begin{equation}\label{content}
 \sum_j(|I_j|+1/S)^\nu\gtrsim_A1.
\end{equation}
Along any sequence of such schedules with $n\to\infty$, every Hausdorff
limit $E$ of the sets $E(h)$ satisfies
$0<\mathcal H^\nu(E)<\infty$. In particular $\dim_H E=1/p$.
\end{theorem}
\begin{proof}
Apply Proposition~\ref{cover} to the intervals $S I_j$. Since
$S\asymp_A n^p$ and $r\le A n^{-p}$,
\[
 \sum_j(|I_j|+1/S)^\nu\gtrsim(r S)^{-\nu}\gtrsim_A1 .
\]
For the limit,
enlarge any countable cover by arbitrarily small amounts to an open
cover, increasing the sum by arbitrarily little. A finite subcover
covers all sufficiently late sets $E(h)$. Sending $n$ to infinity in \eqref{content}, then the enlargement
to zero, gives positivity.

For the upper bound, the part of each gap within distance $t$ of
an endpoint has length $\min(2t,q_i)$. Thus for $0<t<1$,
\[
 |E(h)_t|=2t+\sum_i\min(2t,h_i/S)
 \lesssim_A t+\sum_{j\ge1}\min(t,j^{-p})\lesssim_A t^{1-\nu}
\]
by \eqref{rank} and \eqref{totalmass}, splitting at $t^{-\nu}$. Since $E_t\subset E(h)_{2t}$ eventually,
the same bound holds for $E$. A maximal $t$-separated subset of $E$
has $O_A(t^{-\nu})$ points by disjoint intervals of radius $t/2$.
Intervals of radius $t$ about them cover $E$, proving finiteness.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=11.5cm,y=.53cm,font=\small]

\node[anchor=east] at (-.024,3) {$H_3$};
\draw[black!35] (0,3)--(1,3);
\draw[line width=.48pt] (0.000000,3) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.108194,3) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.261204,3) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.369398,3) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.630602,3) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.738796,3) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.891806,3) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (1.000000,3) ++(0,-.21)--++(0,.42);
\node[anchor=east] at (-.024,2) {$H_6$};
\draw[black!35] (0,2)--(1,2);
\draw[line width=.48pt] (0.000000,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.007179,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.017331,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.024510,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.041842,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.049021,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.059173,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.066352,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.101015,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.108194,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.118347,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.125526,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.142857,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.150036,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.160189,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.167368,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.243872,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.251051,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.261204,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.268383,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.285714,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.292893,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.303046,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.310225,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.344888,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.352067,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.362219,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.369398,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.386730,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.393908,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.404061,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.411240,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.588760,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.595939,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.606092,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.613270,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.630602,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.637781,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.647933,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.655112,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.689775,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.696954,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.707107,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.714286,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.731617,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.738796,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.748949,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.756128,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.832632,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.839811,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.849964,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.857143,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.874474,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.881653,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.891806,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.898985,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.933648,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.940827,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.950979,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.958158,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.975490,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.982669,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.992821,2) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (1.000000,2) ++(0,-.21)--++(0,.42);
\node[anchor=east] at (-.024,0) {Sorted $H_6$};
\draw[black!35] (0,0)--(1,0);
\draw[line width=.48pt] (0.000000,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.177520,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.254025,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.330530,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.365193,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.399856,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.434519,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.469182,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.486513,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.503845,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.521176,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.538508,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.555839,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.573170,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.590502,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.607833,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.617986,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.628139,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.638291,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.648444,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.658596,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.668749,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.678901,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.689054,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.699206,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.709359,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.719511,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.729664,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.739817,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.749969,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.760122,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.770274,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.777453,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.784632,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.791811,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.798990,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.806169,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.813348,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.820527,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.827706,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.834885,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.842063,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.849242,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.856421,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.863600,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.870779,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.877958,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.885137,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.892316,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.899495,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.906674,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.913853,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.921032,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.928211,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.935390,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.942569,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.949747,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.956926,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.964105,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.971284,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.978463,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.985642,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (0.992821,0) ++(0,-.21)--++(0,.42);
\draw[line width=.48pt] (1.000000,0) ++(0,-.21)--++(0,.42);
\node[anchor=east] at (-.024,1) {$C_\rho$};
\draw[line width=2.6pt] (0.000000,1)--(0.012193,1);
\draw[line width=2.6pt] (0.017244,1)--(0.029437,1);
\draw[line width=2.6pt] (0.041631,1)--(0.053824,1);
\draw[line width=2.6pt] (0.058875,1)--(0.071068,1);
\draw[line width=2.6pt] (0.100505,1)--(0.112698,1);
\draw[line width=2.6pt] (0.117749,1)--(0.129942,1);
\draw[line width=2.6pt] (0.142136,1)--(0.154329,1);
\draw[line width=2.6pt] (0.159380,1)--(0.171573,1);
\draw[line width=2.6pt] (0.242641,1)--(0.254834,1);
\draw[line width=2.6pt] (0.259885,1)--(0.272078,1);
\draw[line width=2.6pt] (0.284271,1)--(0.296465,1);
\draw[line width=2.6pt] (0.301515,1)--(0.313708,1);
\draw[line width=2.6pt] (0.343146,1)--(0.355339,1);
\draw[line width=2.6pt] (0.360390,1)--(0.372583,1);
\draw[line width=2.6pt] (0.384776,1)--(0.396970,1);
\draw[line width=2.6pt] (0.402020,1)--(0.414214,1);
\draw[line width=2.6pt] (0.585786,1)--(0.597980,1);
\draw[line width=2.6pt] (0.603030,1)--(0.615224,1);
\draw[line width=2.6pt] (0.627417,1)--(0.639610,1);
\draw[line width=2.6pt] (0.644661,1)--(0.656854,1);
\draw[line width=2.6pt] (0.686292,1)--(0.698485,1);
\draw[line width=2.6pt] (0.703535,1)--(0.715729,1);
\draw[line width=2.6pt] (0.727922,1)--(0.740115,1);
\draw[line width=2.6pt] (0.745166,1)--(0.757359,1);
\draw[line width=2.6pt] (0.828427,1)--(0.840620,1);
\draw[line width=2.6pt] (0.845671,1)--(0.857864,1);
\draw[line width=2.6pt] (0.870058,1)--(0.882251,1);
\draw[line width=2.6pt] (0.887302,1)--(0.899495,1);
\draw[line width=2.6pt] (0.928932,1)--(0.941125,1);
\draw[line width=2.6pt] (0.946176,1)--(0.958369,1);
\draw[line width=2.6pt] (0.970563,1)--(0.982756,1);
\draw[line width=2.6pt] (0.987807,1)--(1.000000,1);

\end{tikzpicture}
\caption{Each tick is a normalized partial sum. The first two rows
approach the set in the third row, shown after five subdivisions.
Sorting the very same steps moves the accumulation to one end.}
\label{fig:clock}
\end{figure}
\subsection{The effect of sorting}
For the Silver lists $H_k$, the two copies of $H_{k-1}$ occupy
the two ends of $[0,1]$, each with relative length
$(\rho^{k-1}-1)/(\rho^k-1)\to1/\rho$. At each fixed depth the
endpoints therefore converge to those of the construction of $C_\rho$.
The largest remaining diameter at depth $d$ is at most $\rho^{-d}$,
so $E(H_k)\to C_\rho$.

Now sort any rate-optimal family in decreasing order. On a subsequence
let $q_{(j)}\to a_j$ for each $j$. The mass after rank $J$ is
$O_A(J^{1-p})$ by Theorem~\ref{main} and \eqref{totalmass}, so the
limit of the sorted endpoint sets is
\[
 \{0,a_1,a_1+a_2,\ldots\}\cup\{1\}.
\]
For $H_k$, \eqref{clock} gives $a_j=\rho^{-\lfloor\lp j\rfloor-2}$
along the full sequence. In either case the countable limit has
dimension zero, so \eqref{content} cannot hold uniformly after sorting.

\subsection{Local convergence}\label{limits}
For a limit $E$ as in Theorem~\ref{dim}, consider a finite choice
of complementary gaps $(a_i,b_i)$ ordered from left to right.
Write $b_0=0$, $w_i=b_i-a_i$, $y_i=a_i-b_{i-1}$ and $y=1-b_k$
for $k$ chosen gaps. The distances $y_i$ may include gaps we
have skipped. For $k=1$ the estimate below rules out a gap touching
either endpoint of $[0,1]$. For $k=2$ it rules out two gaps meeting
at a point. Uniformity in $k$ will let us control successive levels
of the construction.

\pagebreak[3]

\begin{theorem}[Ordered gaps and local geometry]\label{tangclock}
The set $E$ is perfect and has length zero. Every such choice of
gaps satisfies
\begin{equation}\label{gapineq}
                    \prod_{i=1}^k w_i^2\le C_A y\prod_{i=1}^k y_i^2 ,
\end{equation}
with one constant $C_A$ independent of the choice and of $k$.
Starting from $[0,1]$, split each interval at its largest complementary
gap, choosing the leftmost in a tie. Let $I_j(x)$ be the depth-$j$
interval containing $x\in E$. Then
\begin{equation}\label{zoom}
 d_H\left(\frac{(E\cap I_j(x))-\min I_j(x)}{|I_j(x)|},\, C_\rho\right)
       \longrightarrow0
 \qquad\text{for }\mathcal H^\nu\text{-almost every }x\in E .
\end{equation}
\end{theorem}

Appendix~\ref{geoproof} uses \eqref{gapineq} to control the splits
whose two children and gap are far from the proportions
$(\rho^{-1},\rho^{-1},\rho^{-2})$. The conclusion concerns
precisely the intervals selected by the largest gaps.

\begin{proof}[Proof of Theorem~\ref{three}]
Use \eqref{rank} and \eqref{totalmass} for the normalized ranks.
Theorems~\ref{dim} and~\ref{tangclock} give
the measure and local convergence assertions.
\end{proof}

\section{Arithmetic tensor costs}\label{audiences}

Fix a schedule and form words of $m$ step indices. Each word carries a
label whose range grows with the sizes of its steps. We transmit the
word over distance one and the label over distance $\ell$. Varying
$\ell$ recovers the power sums of $q$. Throughout this section we
let $m\to\infty$ at fixed $n$ before varying the schedule.

\subsection{Arithmetic comparison at two sites}\label{atgmain}
At two sites a unit distance apart, a shared index with $D$ values
is the diagonal tensor $I_D=\sum_{i=1}^D e_i\otimes e_i$, where
$e_i$ are coordinate vectors. An index with $r$ values costs $\lp r$.
Applying linear maps at the two sites gives precisely the matrices
$UV^{\mathsf T}$ of rank at most $r$, with $r$ columns in each factor.
For $D=D_m$ we allow the two errors of~\cite{ATG},
\begin{equation}\label{arithmetic}
 I_D=Z+2^z B+E,\qquad 2^bZ,\ B\ \text{integral},\qquad
 b/z\to0,\qquad \|E\|_F=o(\sqrt D)
\end{equation}
where $b\ge0,z\ge1$ are integers depending on $m$ and $\|\cdot\|_F$
is the Frobenius norm. The modular error $2^zB$ may be large, while
the small Euclidean error $E$ may change residues. The robust cost per
letter is the infimum of $\limsup_m m^{-1}\lp\operatorname{rank}Z$
over these representations. By rank subadditivity, splitting $Z$ into
$2^{o(m)}$ summands and charging for the largest rank leaves this
infimum unchanged. The next lemma is the diagonal case of the rank bound under
norm and divisibility errors in~\cite{ATG}. We give the proof
as in~\cite{hexagon:2612.03862v1}.
\begin{lemma}[Stability of diagonal rank]\label{wirebound}
Every representation \eqref{arithmetic} has
$\operatorname{rank}Z\ge(1-o(1))D$.
\end{lemma}
\begin{proof}
Put $A=I_D-E$ and $k=\operatorname{rank}A$. On $\ker A$, $E$ acts as
the identity, so $D-k\le\|E\|_F^2=o(D)$. Take a nonzero $k$-minor.
If $r=\operatorname{rank} Z<k$, expand this minor by columns of $Z+2^zB$.
Every nonvanishing term uses at most $r$ columns of $Z$. The
determinant is therefore a nonzero integer multiple of
$2^{z(k-r)-br}$. Hadamard's inequality and the
arithmetic--geometric mean inequality give
\[
 2^{z(k-r)-br}\le|\det A_{I,J}|
 \le(\|A\|_F/\sqrt k)^k=2^{o(D)} .
\]
Since $z\ge1$ and $b=o(z)$ this implies $k-r=o(D)$.
\end{proof}
\subsection{A lower bound by contraction}\label{atgpre}
Place four sites $o,a,c,b$ at $-1,0,\ell/2,\ell$ for $\ell>0$.
Use one vector space per site. A label with $D$ values shared on
sites $I$ is $\D_I(D)=\sum_{i=1}^D\bigotimes_{v\in I}e_i$ with
trivial factors elsewhere. A wire is a two-site label. A product
groups indices at each site. A restriction applies one linear map
per site. A direct sum uses disjoint coordinate blocks at every site.
We study the block
\begin{equation}\label{mixed}
 Y=\D_{oa}(N)\otimes\D_{abc}(D)
 =\sum_{i=1}^N\sum_{j=1}^D
 e^{(o)}_i\otimes e^{(a)}_{ij}\otimes e^{(c)}_j\otimes e^{(b)}_j .
\end{equation}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.05cm,y=1cm,font=\small]
\draw[thick] (0,0)--node[above] {$i$}node[below] {$1$} (3,0)
 --node[above] {$j$}node[below] {$\ell/2$}(5,0)
 --node[above] {$j$}node[below] {$\ell/2$}(7,0);
\foreach \x/\n in {0/o,3/a,5/c,7/b}{\fill (\x,0) circle (1.6pt);
\node[above] at (\x,.22) {$\n$};}
\end{tikzpicture}
\caption{A word $i$ goes to two sites and its label $j$ to three.
The middle site $c$ keeps the two copies of $j$ equal.}
\label{fig:geometry}
\end{figure}

A wire of length $u$ and dimension $d$ costs $u\lp d$. Costs add in
a product. For a sequence $T_m$ replace $I_D$ in \eqref{arithmetic}
by $T_m$ and require $\|E\|_F=o(\|T_m\|_F)$. Let $Z$ be a sum of
$2^{o(m)}$ restrictions of wire products, each of cost at most $C_m$.
The robust cost is the infimum of $\limsup C_m/m$. Exact cost further
requires $B=E=0$. In both cases $b/z\to0$ in \eqref{arithmetic},
where the symbol $b$ in that formula denotes a denominator exponent.

\begin{lemma}\label{line}
A block \eqref{mixed} can be built exactly at cost
$\cost(Y)=\lp N+\ell\lp D$. Every robust representation of a
sequence of such blocks has $C_m\ge\cost(Y)-o(m)$.
\end{lemma}
\begin{proof}
Use the three wires in Figure~\ref{fig:geometry}, projecting unequal
indices to zero at $c$. For the converse, contract that site against
a vector of independent uniform signs. The expected squared error
is $\|E\|_F^2=o(ND)$, so some choice keeps it $o(ND)$.
Flatten the remaining tensor into a matrix with $a$ on one side
and $(o,b)$ on the other. Its target is $I_{ND}$ up to signs.
The contraction and sign corrections preserve both lattices.
Lemma~\ref{wirebound} forces the flattened $Z$ to have rank
$(1-o(1))ND$.

Consider one summand after contraction. Write $r_o,r_b$ for its
matrix ranks isolating $o,b$ respectively. At any point strictly
between $o$ and $a$, fixing all crossing wire labels makes a product
across the cut. Thus the sum of crossing log dimensions is at least
$\lp r_o$. At almost every point between $a$ and $b$ it is at least
$\lp r_b$ since $c$ was contracted. Integrating gives
$C_m\ge\lp r_o+\ell\lp r_b$ for a nonzero summand.
Its central flattening has rank at most $\min(r_o D,Nr_b)$, by
restricting either outer factor to its image. If
$C_m\le\cost(Y)-\eta m$ for a fixed $\eta>0$, each such rank is at
most $ND\,2^{-\eta m/(1+\ell)}$. Even their sum is $o(ND)$, a
contradiction.
\end{proof}
\subsection{The cost of a direct sum}
For each $m$ partition words into polynomially many types $\tau$.
There are $N_\tau\ge1$ words of a given type and each carries one of
$\lfloor Q_\tau\rfloor$ labels, where $1\le N_\tau,Q_\tau\le2^{O(m)}$
and $N_\tau$ is integral. Use the tensor
\begin{equation}\label{routing}
 T_m=\bigoplus_\tau Y_\tau,\quad
 Y_\tau=\D_{oa}(N_\tau)\otimes\D_{abc}(\lfloor Q_\tau\rfloor),\quad
 \F_m(s)=\frac1m\lp\sum_\tau N_\tau Q_\tau^s .
\end{equation}
Thus $o,a$ know the word and $a,b,c$ know its label. The direct sum
also reveals the type to all sites. Write $\C_{\rm ex}(\ell),\C(\ell)$
for the exact and robust costs of this sequence.

The exact cost must pay for the most expensive type. With a small
relative Euclidean error we may discard rare types, so the robust cost
pays for a typical type. Typicality is measured by the squared norm
at $s=1$, even if the second label has price $\ell$. This
mismatch explains the tangent line below.

\begin{theorem}[Exact cost and its tangent]\label{tangent}
Suppose $\F_m(s)\to\F(s)$ for $s>0$ and $\F$ is differentiable at $1$.
Then
\begin{equation}\label{tang}
 \C_{\rm ex}(\ell)=\F(\ell),\qquad
 \C(\ell)=\F(1)+(\ell-1)\F'(1).
\end{equation}
\end{theorem}
\begin{proof}
Put $A_\tau=m^{-1}\lp N_\tau$, $B_\tau=m^{-1}\lp Q_\tau$.
Every line $A_\tau+sB_\tau$ lies below $\F_m(s)$ and the highest is
within $O(\log(m+1)/m)$ of it. Moreover
\[
 m^{-1}\cost(Y_\tau)=A_\tau+\ell B_\tau+O_\ell(1/m),\qquad
 \|Y_\tau\|_F^2=N_\tau\lfloor Q_\tau\rfloor.
\]
Build all blocks separately for the upper bound and project onto
a block maximizing $A_\tau+\ell B_\tau$ for the lower bound.
Lemma~\ref{line} gives the exact formula.

For the robust formula keep the types with
$A_\tau+B_\tau\ge\F_m(1)-m^{-1/2}$. The others contain at most
$2^{1-\sqrt m}\mathrm{poly}(m)$ of the squared norm. Every retained
line nearly touches $\F_m$ at $1$, so $B_\tau\to\F'(1)$ uniformly
there. Indeed evaluate the line at $1\pm\xi$, let $m\to\infty$,
then take $\xi\downarrow0$. The two secant slopes squeeze $B_\tau$.
Building only retained blocks and putting the rest into $E_m$ gives
the upper bound.

Conversely, averaging the squared errors in \eqref{arithmetic} gives a
retained block with vanishing relative error. Projection onto it at each
site preserves both lattices and composes with the local maps. Lemma~\ref{line} therefore gives the reverse inequality. This also gives a relative entropy formula for the cost gap. Set
$\mu_{m,s}(\tau)=N_\tau Q_\tau^s\,2^{-m\F_m(s)}$. Then
\[
 \frac{\Dkl(\mu_{m,1}\Vert\mu_{m,\ell})}{m}
 =\F_m(\ell)-\F_m(1)-(\ell-1)\F_m'(1)
 \longrightarrow\C_{\rm ex}(\ell)-\C(\ell),
\]
since the same secant argument gives $\F_m'(1)\to\F'(1)$.
\end{proof}
\subsection{The tensor of a step distribution}\label{direct}
For any schedule with $S>0$, take the positive support of $q$ as the
alphabet. Put $d_i=q_i/\min_{q_j>0}q_j$ on this support and $D=\sum_i d_i$.
The type $\tau$ of a word records the multiplicities $(m_i)$ of its
letters. In \eqref{routing} take
\[
 N_\tau=\binom{m}{m_1,m_2,\ldots},\qquad Q_\tau=\prod_i d_i^{m_i}.
\]
There are polynomially many types in $m$ for each fixed schedule,
and $Q_\tau\ge1$. Write $\C_{h,\rm ex},\C_h$ for the two costs
and $\Delta_h=\C_{h,\rm ex}-\C_h$ for their difference.

\begin{theorem}[Arithmetic costs of the step distribution]\label{stepcost}
For every $\ell>0$,
\begin{align}
 \C_{h,\rm ex}(\ell)&=\ell\lp D+(1-\ell)H_\ell(q),\label{exactstep}\\
 \C_h(\ell)&=\ell\lp D+(1-\ell)H(q).\label{robuststep}
\end{align}
Their difference is the relative entropy
\[
 \Delta_h(\ell)=\lp\sum_iq_i^\ell-(1-\ell)H(q)
 =\Dkl\!\left(q\,\middle\Vert\,\frac{(q_i^\ell)_i}{\sum_j q_j^\ell}\right).
\]
\end{theorem}
\begin{proof}
By the multinomial theorem $\F_m(s)=\lp\sum_i d_i^s
=s\lp D+\lp\sum_i q_i^s$ for every $m$. Its value and derivative at
$1$ are $\lp D$ and $\lp D-H(q)$. Apply Theorem~\ref{tangent} and
expand the relative entropy.
\end{proof}

The term $\ell\lp D$ cancels in the difference. In particular,
$2\C_h(1/2)-\C_h(1)=H(q)$, so two robust costs suffice to read
the Shannon bound in \eqref{front}.

\begin{corollary}[Three critical exponents]\label{critcost}
Let $h=h^{(n)}$ satisfy $\E_n(h)\le A n^{-p}$ and let $E$ be any
subsequential Hausdorff limit of $E(h)$. Then
\begin{equation}\label{triple}
 \dim_H E
 =\inf\{\beta>0:\limsup_n\textstyle\sum_i q_i^\beta<\infty\}
 =\inf\{\ell>0:\limsup_n\Delta_h(\ell)<\infty\}
 =\nu .
\end{equation}
For each fixed $\ell>0$,
\begin{equation}\label{xover}
 \Delta_h(\ell)
 =\lp\sum_{j=1}^n j^{-p\ell}+O_{A,\ell}(1)
 =\begin{cases}
  O_{A,\ell}(1),&\ell>\nu,\\
  \lp\ln n+O_A(1),&\ell=\nu,\\
  (1-p\ell)\lp n+O_{A,\ell}(1),&\ell<\nu .
 \end{cases}
\end{equation}
\end{corollary}
\begin{proof}
Theorem~\ref{frontier} gives $H(q)=O_A(1)$. Hence Theorem~\ref{stepcost}
and \eqref{series} reduce both thresholds on the right of \eqref{triple}
to convergence of $\sum_{j\ge1}j^{-p\ell}$. Integral comparison yields
\eqref{xover}. The dimension on the left follows from Theorem~\ref{three}.
\end{proof}

Of the three quantities in \eqref{triple}, only the Hausdorff dimension
can change when the steps are sorted (Figure~\ref{fig:clock}).

\subsection{The complete binary tree}
The step law $q$ of $H_k$ lives on the \emph{internal nodes} of a complete tree with $2^k$ leaves.
At depth $d=k-1-v_2(i)$ there are $2^d$ such nodes. By \eqref{clock},
each carries probability
\[
 q_i=\frac{1+\rho^{k-d-2}}{\rho^k-1}\ \longrightarrow\ \rho^{-d-2}
 \qquad(d\text{ fixed}).
\]
Thus the limiting depth law is geometric with mass
$(1-r)r^d$, $r=2/\rho$. The entropy contribution at depth $d$
is bounded by a constant times $(d+1)r^d$, since $q_i\asymp\rho^{-d}$
uniformly for $0\le d<k$. Consequently
\begin{equation}\label{silverH}
 \lim_{k\to\infty} H(q(H_k))
 =\sum_{d\ge0}(1-r)r^d\,p(d+2)=2p(1+\rho)=8.6827\ldots\ \text{bits}.
\end{equation}
Uniform sampling of the $2^k$ leaves would instead give entropy $k$.

\para{Limiting costs of the Silver schedules}
For $H_k$ the minimum step is $\sqrt2$, so $\lp D=pk+O(1)$.
The same depth count gives, for every fixed $\ell>0$,
\[
 2^{\C_{H_k,\rm ex}(\ell)}
 =\sum_i d_i^\ell\asymp_\ell
 \rho^{k\ell}\sum_{d=0}^{k-1}(2/\rho^\ell)^d .
\]
Combining this geometric series with \eqref{robuststep} and \eqref{silverH},
\begin{equation}\label{twoforms}
 \lim_k\frac{\C_{H_k,\rm ex}(\ell)}{k}=\max\{1,p\ell\},
 \qquad
 \lim_k\frac{\C_{H_k}(\ell)}{k}=p\ell .
\end{equation}
The two limiting costs first agree at $\ell=1/p$, precisely the
critical R\'enyi order. At that length their unscaled difference
still grows as $\lp k+O(1)$.

\section{The order of the steps}\label{problems}

Permuting the steps preserves every power sum of $q$ and both
arithmetic costs of Section~\ref{direct}. To study the effect of order,
we specify in addition which labels belong to each successive prefix.

\subsection{Relative entropy of successive prefixes}\label{time}

Add a label $0$ of weight one and put
\[
 A_i=1+\sum_{j=1}^i h_j,\qquad
 \pi_i=\frac{(1,h_1,\ldots,h_i,0,\ldots,0)}{A_i},\qquad
 L_i=\Dkl(\pi_{i-1}\Vert\pi_i).
\]
Conditioning $\pi_i$ on times strictly before $i$ gives $\pi_{i-1}$.
For the step tensor of $(1,h_1,\ldots,h_n)$, retain only the type
blocks whose words use letters from $0$ through $i$. Keep the same
divisor $\alpha$, the smallest positive weight in the full list.
The multinomial formula gives the robust cost $K_i=\lp(A_i/\alpha)$
at unit price. Hence
\begin{equation}\label{prefix}
  L_i=\lp\frac{A_i}{A_{i-1}}=K_i-K_{i-1},\qquad
 \sum_{i=1}^n L_i=K_n-K_0=\lp A_n .
\end{equation}
The sum is fixed under permutation. The largest increment can change.

\begin{proposition}[One large increment]\label{jump}
Put $L_{\max}=\max_i L_i$. Every nonnegative list satisfies
\begin{equation}\label{jumplower}
 \E_n(h)\ge\frac{1}{18}\,2^{\,2L_{\max}-\sum_i L_i}.
\end{equation}
\end{proposition}
\begin{proof}
Choose $i$ attaining $L_{\max}$ and put $u=2^{L_i}$. If $u<3$,
\eqref{flat} gives $\E_n(h)\ge1/(2A_n)\ge u^2/(18A_n)$. Otherwise
$d=(h_i-1)/A_{i-1}\ge u-2\ge u/3$. Put $s=\sum_{j>i}h_j$.
Use the asymmetric Huber function of Tsai et al.~\cite[Lemma~3.1]{TFZH}
with derivative $\min\{1/A_{i-1},\max\{x,-d/(1+2s)\}\}$.
Starting at one, the prefix ends at $1/A_{i-1}$, step $i$ lands at
$-d$, and the suffix stays on the negative constant slope. Thus
\[
 \E_n(h)\ge\frac{d^2}{1+2s}\ge\frac{u^2}{18A_n}.
\]
\end{proof}
\subsection{Dependence on the order of the steps}\label{questions}
For a quadratic with Hessian $A$, the linear factors $I-h_i A$
commute. A change on one side of the minimizer suffices to break this
invariance. Take $f(0)=0$, $f'(x)=\max(x,-\delta)$ and $x_0=1$, with
$\delta=(1+4\sqrt2)^{-1}$. Direct substitution in \eqref{setup} gives
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
$h$ & $x_1$ & $x_2$ & $x_3$ & $2f(x_3)$\\
\midrule
$(\sqrt2,2,\sqrt2)$ & $-0.4142$ & $-0.1138$ & $0.0471$ & $0.00222$\\
$(2,\sqrt2,\sqrt2)$ & $-1.0000$ & $-0.7876$ & $-0.5751$ & $0.15022$\\
\bottomrule
\end{tabular}
\end{center}
The last entry in the second row exceeds the \emph{worst-case} error
$(2\rho^2-1)^{-1}=0.09383\ldots$ of the first row.
More generally, move the largest step of $H_k$ to the beginning and
denote the resulting list by $\widetilde h$. With $n=2^k-1$ and $W=\rho^k$ this
step takes $1$ to $-d=-W/\rho^2$. The sum of the remaining steps is
$s=2(W/\rho-1)$. For $\delta=d/(1+2s)$ all the remaining gradients
equal $-\delta$, so
\begin{equation}\label{permutation}
       \E_{2^k-1}(\widetilde h)\ge
       \frac{d^2}{1+2s}=\frac{W^2/\rho^4}{4W/\rho-3}.
\end{equation}
In fact $\E_n(\widetilde h)\asymp W$. The first step increases the
distance to $x_\star$ by a factor of at most $1+\widetilde h_1$.
Two copies of $H_{k-1}$ remain. The first increases the distance by
at most a factor of two, since $C_{W/\rho}(s',r;x_\star)\ge0$ and
$F_r\ge f_\star$ imply $\|u_r-x_\star\|,\|v_r\|\le\|s'-x_\star\|$
for its input $s'$ and output $r$. Applying Proposition~\ref{upper}
to the second copy gives the upper bound. Thus the ratio of the two
worst-case errors is of order $W^2$, even though
$V_\nu(\widetilde h)\ge V_\nu(H_{k-1})=2^{k-1}$ by
Proposition~\ref{exactlaw}.

Write $B(h)=\max_i A_i/A_{i-1}=2^{L_{\max}}$. In $H_k$, step $i$ with
$v_2(i)=j$ follows a copy of $H_j$, possibly empty. Thus
$A_i/A_{i-1}\le1+\rho^{-j}+\rho^{-1}\le\rho$, with equality at $i=1$. Moving the largest step to the front raises
$L_{\max}$ from $p$ to $\lp W+O(1)$. The bound \eqref{jumplower}
has the correct order for both permutations.

\subsection{Two consecutive long steps}
A permutation can preserve the largest prefix ratio in both directions
and still put two long steps next to one another. We also track the
entropy loss of~\cite{hexagon:2612.03862v1}. Recursively split each
block at its largest step, choosing the leftmost in a tie. For each
$h_i>1$ let $X_i,Y_i$ be the child scales and put
\begin{equation}\label{observed}
 e_i=h_i-1,\qquad Q_i=\frac{(X_i,Y_i,e_i)}{X_i+Y_i+e_i},
 \qquad Q_*=(\rho^{-1},\rho^{-1},\rho^{-2}).
\end{equation}
Define the total weighted loss by
\begin{equation}\label{entropysum}
 \mathcal L(h)=\sum_{h_i>1}e_i^\nu\Dkl(Q_i\Vert Q_*).
\end{equation}
For a rate-optimal family $\mathcal L(h)=O_A(n)$
by~\cite{hexagon:2612.03862v1}. Write $h^{\rm rev}$ for the reversed list.

Suppose $h_i,h_{i+1}>1$ and put $a=A_{i-1}$, $s=A_n-A_{i+1}$. Then
\begin{equation}\label{pairtest}
 \E_n(h)\ge\frac{2(h_i-1)(h_{i+1}-1)-2s-1}{a^2}.
\end{equation}
Indeed, take $x_0=1$, $f(0)=0$ and $f'(x)=\min(x,1/a)$. The prefix
ends at $1/a$. The next step lands on the negative half-line, so
$x_{i+1}=(h_i-1)(h_{i+1}-1)/a$. The suffix moves left by at most
$s/a$. Now use the tangent bound $2f(x)\ge 2x/a-1/a^2$.

\begin{proposition}[An obstruction to a converse]\label{adjacent}
For each $k\ge3$ there is a permutation $G_k$ of $H_k$ with
$n=2^k-1$ such that
\begin{align*}
 B(G_k)&=B(G_k^{\rm rev})=B(H_k)=\rho,\qquad
 2^{k-2}\le V_\nu(G_k)\le2^k,\\
 \mathcal L(G_k)&\asymp n,\qquad
 \liminf_{k\to\infty}\E_n(G_k)\ge2/\rho .
\end{align*}
\end{proposition}
\begin{proof}
Write $P=H_{k-2}$, $U=\rho^{k-2}$, $c=1+U/\rho$ and $d=1+U$.
The block $P$ has scale $U$. Move $d$ just ahead of the first $c$,
leaving every other step in order,
\[
 H_k=(P,c,P,d,P,c,P),\qquad G_k=(P,d,c,P,P,c,P).
\]
Both $G_k$ and its reversal begin with $P$, for which $B(P)=\rho$.
Thereafter each step is at most $1+U$ and the preceding scale is at
least $U$, so the ratio is at most $2+1/U\le\rho$.
The first copy of $P$ gives $V_\nu(G_k)\ge V_\nu(P)=2^{k-2}$
by Proposition~\ref{exactlaw}. Singletons give the upper bound.

For the entropy estimate the root alone contributes order $n$,
since $e_i=U$ there and its left proportion is $\rho^{-2}$.
In each copy of $P$, a split whose sublist meets neither end of
the copy is unchanged. Indeed it is bounded on both sides by larger
steps of the same copy. Only the two extreme paths can therefore
change. At each depth each path contributes at most one term,
and its weight halves at each successive depth. Summing over the
four copies and the three separating steps gives $O(U^\nu)=O(n)$,
since the divergence is bounded.

Finally, apply \eqref{pairtest} to $d,c$ with $a=U$ and $s=3(U-1)+c$.
This gives $\E_n(G_k)\ge 2/\rho-(2s+1)/U^2\to2/\rho$.
\end{proof}

\subsection{Realizability of limiting sets}
Let $E\subset[0,1]$ be compact and perfect with endpoints $0,1$,
$0<\mathcal H^\nu(E)<\infty$ and $|E_t|=O(t^{1-\nu})$.
Suppose every finite ordered selection of its gaps satisfies
\eqref{gapineq} with a common constant. Is $E$ a Hausdorff limit of $E(h)$ with $\sup_n n^p\E_n(h)<\infty$ along some sequence of budgets?
The set $C_\rho$ occurs by \eqref{silver}. A first test would allow
a different relative gap at each depth while keeping equal children.

\subsection{Order-sensitive arithmetic comparison}
By \eqref{prefix}, $A_j=2^{K_j-K_0}$. Thus the ordered prefix costs
recover every step by subtraction, and \eqref{pairtest} uses only
$j=i-1,i,i+1,n$. The largest increment alone misses $G_k$ even in
both directions. Can one combine restrictions to consecutive intervals
into a tensor on a fixed set of sites whose arithmetic comparison
implies the covering and counting estimates of Proposition~\ref{cover}
directly?
A first step would be to derive the obstruction in \eqref{pairtest}
from such a comparison.

\phantomsection\addcontentsline{toc}{section}{References}
\markboth{The order of the steps}{The order of the steps}
\begingroup
\small
\makeatletter\let\@mkboth\@gobbletwo\makeatother

\endgroup
\clearpage
\appendix

\renewcommand{\theHtheorem}{app.\thesection.\arabic{theorem}}
\renewcommand{\theHequation}{app.\thesection.\arabic{equation}}
\setlength{\abovedisplayskip}{6.4pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{6.4pt plus 2pt minus 3pt}
\titleformat{\section}[block]{\centering\normalfont\large\bfseries}{Appendix \thesection.}{.45em}{}

\section{Covers and local limits}\label{geoproof}
\subsection{Equality in the covering problem}\label{coversec}
The exponent in \eqref{contentdef} is uniquely determined by the
requirement that replacing a block of scale $\rho X$ by its two
equal children preserve the sum of the powers of the scales.
Indeed, $\rho^\nu=2$. The same balance holds for optimal covers
without a restriction to subtrees, as in Figure~\ref{fig:covers}.

\begin{proposition}\label{exactlaw}
For the Silver schedule, $V_\nu(H_k)=2^k$. Moreover, among nonempty
lists with all steps greater than one, the sum in
\eqref{entropysum} vanishes precisely for the lists $H_k$, $k\ge1$.
\end{proposition}
\begin{proof}
Any $m$ successive points of $\mathcal X(H_k)$ span an interval of
length at least $m^p-1$. We argue by induction, starting at $k=0$.
For points contained in one copy of $H_{k-1}$ the assertion follows
from the induction hypothesis. Otherwise there are $a,b$ points in
the two copies, where $a+b=m$ and $a,b\le2^{k-1}$. The length plus
one is at least $a^p+b^p+\rho^{k-2}$. This suffices since
\[
 (a+b)^p-a^p-b^p\le (2^k)^p-2(2^{k-1})^p=\rho^{k-2},
\]
by monotonicity in both arguments. Each interval thus costs at least
the number of points it contains, with equality for the full span.

For the second assertion, the largest step of $H_k$ is its middle
step. The two child scales are $\rho^{k-1}$ and its excess over one
is $\rho^{k-2}$, so $Q_i=Q_*$ at the root and recursively at every
vertex. Conversely, zero divergence imposes $Q_i=Q_*$ at each split.
By induction the two sublists are Silver lists, allowing $H_0$.
Their scales are equal, whence their depths agree, and the third
coordinate fixes the joining step by \eqref{silver}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.54cm,y=.66cm,font=\small]
\foreach \y/\t/\r in {2/{one interval}/{(\rho^2)^\nu=4},1/{two intervals}/{2\rho^\nu=4},0/{four singletons}/{4\cdot1^\nu=4}}{
  \node[anchor=east] at (-.26,\y){\t};
  \draw[black!33] (0,\y)--(4.82843,\y);
  \node[anchor=west] at (5.15,\y){$\r$};}
\draw[line width=3.3pt,black!50] (0,2)--(4.82843,2);
\draw[line width=3.3pt,black!50] (0,1)--(1.41421,1) (3.41421,1)--(4.82843,1);
\foreach \x in {0,1.41421,3.41421,4.82843}{
 \foreach \y in {0,1,2}{\fill (\x,\y) circle (2.25pt);}}
\node at (.7071,2.51) {$\sqrt2$};
\node at (2.4142,2.51) {$2$};
\node at (4.1213,2.51) {$\sqrt2$};
\end{tikzpicture}
\caption{Three minimizing covers of $\mathcal X(H_2)$. The heavy
segments represent intervals and the dots represent partial sums.
The labels above the first row are step sizes.}
\label{fig:covers}
\end{figure}
\subsection{Proof of the local limit}
We record the inputs for this refinement. Given $X,b,Y>0$, set
\begin{equation}\label{split}
 W=X+b+Y,\qquad Q=(X,Y,b)/W,\qquad
 \kappa=\frac{Q_{01}}{Q_0Q_1}=\frac{bW}{XY}.
\end{equation}
The coordinates of $Q$ are indexed by $0,1,01$, in that order.
Write $d=\min(1,\|(X/b,Y/b)-(\rho,\rho)\|)$ and
$K=p/(2-\sqrt2)$. The local entropy loss estimate
of~\cite[Section~4.2]{hexagon:2612.03862v1} gives
\begin{equation}\label{scalar}
 b^\nu\ln\kappa\ge K(W^\nu-X^\nu-Y^\nu)+cb^\nu d^2
\end{equation}
for an absolute $c>0$. The second input is the ordinary turn
and terminal estimate of~\cite[Appendix~C]{hexagon:2612.03862v1}. Given $\epsilon>0$, there are
constants $\Delta,\Lambda>1$ such that any chosen subsequence
$h_{j_1},\ldots,h_{j_k}>\Delta+\Lambda$ in temporal order satisfies
\begin{equation}\label{ordinary}
 \prod_{i=1}^k\frac{h_{j_i}-\Delta}{\Delta+\sum_{j_{i-1}<a<j_i}h_a}
   \le e^{k\epsilon}\sqrt{2\E_n(h)(1+\sum_{a>j_k}h_a)},\qquad j_0=0 .
\end{equation}
Indeed, use the circular arc construction there for each selected
step. The gain of a turn is at least $e^{-\epsilon}$ times the
corresponding factor on the left. If $G$ is the product of the gains
and $s$ the sum of the remaining steps, the terminal estimate gives
$\E_n(h)\ge G^2/(2(1+s))$. These two inequalities give \eqref{ordinary}.

\begin{proof}[Proof of Theorem~\ref{tangclock}]
Pass to the convergent subsequence. The neighborhood bound in
Theorem~\ref{dim} implies zero length. A fixed open complementary gap
$(a,b)$ is the limit of a single step interval, since both endpoints
are approached and every compact subinterval in its interior eventually
contains no points of $E(h)$. Fix any finite list of gaps in spatial order and use the notation of
Section~\ref{limits}.
Apply \eqref{ordinary} to the approximating steps. Clear the
denominators and divide by $S^k$. Keep the list, $\epsilon$ and
$\Delta$ fixed as $n$ tends to infinity. Each chosen step divided
by $S$ tends to $w_i$ and the right side is bounded using
$\E_n(h)S=O_A(1)$. Now let $\epsilon$ tend to zero for this finite
list and square to obtain \eqref{gapineq}.
Thus no gap touches an endpoint and no two gaps touch each other.
An isolated point would violate one of these facts.

\para{A finite total defect}
At each vertex of the limiting tree use the true interval lengths
$X,b,Y$, without padding. Write $\ell_v=\ln\kappa_v$ and $d_v$
for the local quantities in \eqref{scalar}. The number of gaps of
width at least $t$ is
$O_A(t^{-\nu})$ by \eqref{rank}, by first testing any finite list of
such gaps. Take all gaps of width at least $t$ in the spatial order
of \eqref{gapineq}. They are an ancestor-closed family. In the product of $\kappa_v=b_vW_v/(X_vY_v)$, each nonroot
internal interval cancels with its occurrence as a child. The
remaining denominator is the product of the unsplit lengths. Thus
\[
 \sum_{b_v\ge t}\ell_v
 =\ln\left(\frac1y\prod_i\frac{w_i}{y_i}\right)
 \le\tfrac12\ln(C_A/y)\le\ln(C_A/t).
\]
For the last inequality use \eqref{gapineq} on the last gap alone,
which gives $y\ge t^2/C_A$. The empty sum is harmless for $C_A\ge1$.
For $0<a\le1$, integrate this bound over thresholds to obtain
\[
 \sum_{b_v\ge a} b_v^\nu\ell_v
 =\int_0^1 \nu t^{\nu-1}\!
   \sum_{b_v\ge\max(a,t)}\ell_v\,dt
 \le \ln C_A+1/\nu .
\]
The remaining closed intervals have total length $O_A(a^{1-\nu})$,
by summing the smaller gap widths using the counting bound and zero
length of $E$. There are $O_A(a^{-\nu})$ of them, so their total
$\nu$-power is $O_A(1)$ by concavity. Summing \eqref{scalar} and
letting $a\downarrow0$ gives
\begin{equation}\label{sumdef}
 \sum_v b_v^\nu d_v^2<\infty .
\end{equation}

\para{Almost-everywhere convergence}
Fix a small $\delta>0$ and call vertices with $d_v\ge\delta$ bad.
For each connected component of bad vertices with top interval $I$,
\[
 |I|^\nu\lesssim\sum_{v\ {\rm in\ the\ component}} b_v^\nu .
\]
Indeed the separating gaps and the first good child intervals exhaust
$I$ up to length zero. A good child has length comparable to its own
gap, which is at most the parent gap by construction. Each parent
has at most two such children. Now use subadditivity of $t^\nu$. The same argument holds
starting at any bad vertex and stopping at its first good descendants.
Along every path the diameters tend to zero, since an interval of
positive length would contain a gap which would force infinitely many
disjoint removals of at least that size.

By \eqref{sumdef} the $\nu$-powers of the top intervals are summable.
Points in infinitely many of them have zero $\mathcal H^\nu$ measure
by covering with tails of the sum. Paths that are eventually all bad
are null too. For any fixed starting depth, cover them by their bad
intervals at depth $j$ and bound the cost by the bad width sum from
depth $j$ onwards. This tends to zero.

Fix an integer $r$. Enlarge each top interval by taking up to $r$ good
ancestors along an uninterrupted good chain. The sum of the $\nu$-powers
is still finite, since a good parent is at most a constant times the
length of either child. Almost every path is eventually good and meets only finitely many of
the enlarged intervals. If one of the next $r$ levels below its
current interval contained a bad vertex, the first such vertex
would start a bad component whose enlargement contains the point.
Thus all these levels are eventually good. Take a countable
intersection over $r$ and $\delta\downarrow0$. At each fixed depth
the rescaled interval endpoints converge to those defining $C_\rho$.
All endpoints belong to the sets and the maximum remaining diameter
tends to $\rho^{-r}$ for fixed $r$. Sending $r$ to infinity proves
the claim.
\end{proof}
\end{document}